\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={A compact Markov chain with exact two-step mixing and a positive minimum jump}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\bits}{\{0,1\}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\title{A compact Markov chain with exact two-step mixing\\and a positive minimum jump}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Holroyd, Hutchcroft and Levy asked whether a stationary Markov chain
on a compact metric space can have independent states at a fixed
positive lag while its jumps are bounded away from zero. We construct
such a chain. Each jump has length at least one, and from every
initial state the law after two steps is the stationary measure.
The transition density is continuous and takes values in $[0,2]$. We partition the space into finitely many
colors and forbid transitions within each color. In a finite
approximation the error in the two-step density comes entirely from
the leaves of a binary forest. It tends uniformly to zero as the
forest grows, while quadratic signs keep the one-step density
nonnegative.
\end{abstract}

\section{The question}

A walk that picks a fresh uniform point of $[0,1]$ at each step
forgets its starting point immediately but can make arbitrarily
short jumps. Alternating between $0$ and $1$ keeps all jumps of
length one but preserves the memory of the starting point forever.
Holroyd, Hutchcroft and Levy ask whether a stationary Markov chain
on a compact metric space can have both independent states at some
positive lag and a uniform positive lower bound on the distance
between consecutive states
\cite[Sections 8 and 10(iii) of the accepted manuscript]{HHL}.

A finite Borel partition into sets of diameter less than the jump
bound would give a finitely dependent proper coloring of the integers
by recording the part visited at each time. Indeed, the Markov
property extends independence at lag $k$ to independence of the
past through time $0$ and the future from time $k$.
Holroyd, Hutchcroft and
Levy rule out reversible chains \cite[Proposition 2 of the accepted
manuscript]{HHL} and explain the obstruction for finite state spaces
\cite[Section 9 of the arXiv version]{HHL}. We give an example with
lag two.

\begin{theorem}\label{thm}
There are a compact metric space $(S,d)$, a Borel probability $\mu$
on $S$ and a continuous $K:S\times S\to[0,2]$ such that
$P(x,dy)=K(x,y)\,\mu(dy)$ is a Markov kernel with invariant
probability $\mu$ and
\[
 P^2(x,\cdot)=\mu,\qquad
 P(x,\{y:d(x,y)\ge1\})=1
 \quad (x\in S).
\]
In particular there is a stationary Markov chain $(X_i)_{i\in\mathbb Z}$
with $X_0$ independent of $X_2$ and $d(X_0,X_1)\ge1$ almost surely.
\end{theorem}

\subsection*{Why a forest?}
We make the color part of the state and require the one-step density
to vanish on pairs of the same color. To see the difficulty, take
bounded functions $F,G$ taking values in $\mathbb R^n$, both
with mean zero under $\mu$. If the density is $1+\ip{F(x)}{G(y)}$, integrating
over the intermediate state gives the two-step density
\[
  1+F(x)^{\mathsf T} A G(y),\qquad A=\E_\mu[G F^{\mathsf T}].
\]
For exact mixing it would suffice to have $A=0$. But the same-color
condition gives $\ip{F(x)}{G(x)}=-1$, so $\operatorname{tr} A=-1$.
Compare the trace argument for finite transition matrices in
Holroyd and Liggett \cite[Section 5 of the arXiv version]{HL}.
Longla \cite[Proposition 6.1]{Longla} relates finite dependence to
nilpotence of the centered transition operator for absolutely
continuous copulas.

We keep the trace equal to $-1$ at every finite stage and spread it
evenly over an increasing number of coordinates. Start with opposite
unit vectors at a root. For an edge with parent and child unit
vectors $e,f$, use the pair $e+\tau f,e-\tau f$, with $\tau=\pm1$.
The two vectors are orthogonal. We use disjoint edges away from
the chosen root, so adding such pairs leaves the diagonal of the
density unchanged. Averaging the outer product over the two signs
gives $ee^{\mathsf T}-ff^{\mathsf T}$. With two children per parent we
can cancel the negative entry at each parent and transfer half of
it to each child. Only the last level survives in $A$.

This cancellation controls two steps. For one step we must also
keep the density nonnegative for every pair of states. The signs
below cancel cross terms between distinct edges on average and
control the interactions between different colors pointwise.

\section{States and signs}

Set $M=2^{73}$ and $N_t=M2^t$ for $t\ge0$. Level $t$ of the forest is
\[
 R_t=\{(h,r): h\in\bits,\ r\in\bits^{72+t}\}.
\]
Each of its $N_t$ vertices $(h,r)$ has children $(h,rb)$ for
$b\in\bits$, where $rb$ denotes concatenation.
A color consists of a root $j=(h,r_0)\in R_0$ and a sign
$\sigma\in\{-1,1\}$. The first three bits of $r_0$ form its type
$c=(a,b,\delta)$, and we set $\tau=(-1)^\delta$.
The state space is
\[
 S=(R_0\times\{-1,1\})\times\prod_{t\ge0}
 \big(\{-1,1\}\times\bits^{72+t}\big).
\]
Write $x=((j,\sigma),(\epsilon_t,z_t)_{t\ge0})$ and let $\mu$
be uniform product measure. Give $S$ the metric
\[
 d(x,y)=\ind_{\{\text{colors differ}\}}+
 \sum_{t\ge0}2^{-t-2}
 \ind_{\{(\epsilon_t,z_t)\text{ differ}\}} .
\]
This metric induces the product topology, since the tails tend to
zero uniformly and any specified finite set of coordinates has
positive minimum weight. Thus $S$ is compact as a product of finite
discrete spaces. The color classes are clopen and have diameter
at most $1/2$.

In the construction each state uses edges in the half of the forest
opposite to its root. The bits $a,b,\delta$ specify the parity of the
active levels, which child to use and the sign $\tau$, respectively.
At level $t$ we need a sign for each string $r$ of length $72+t$.
Averaging over $z_t$ should make the signs for distinct $r$ orthogonal. For two
fixed states of different types we want cancellation when summing
over $r$, even if one string is extended by a bit. The two averages
involve different variables.

For $c\in\bits^3$ and a bit string $r$ of length $m$, split $r$
from the left into complete blocks of six bits and a remaining suffix.
In each complete block write the bits as
$(u_1,v_1,u_2,v_2,u_3,v_3)$. Define
\[
 q_c(r)=\sum_{\text{complete blocks}}\sum_{i=1}^3 c_i u_i v_i
 \pmod 2,\qquad
 W_c(r,z)=(-1)^{q_c(r)+r\cdot z},\quad z\in\bits^m.
\]
The dot product is taken modulo two. With $72$ bits at each root
we have twelve complete blocks from the outset, enough to make the sum
of the bounds in Lemma~\ref{positive} smaller than one.

\begin{lemma}\label{signs}
For uniform $z\in\bits^m$,
$\E_z W_c(r,z) W_c(r',z)=\ind_{\{r=r'\}}$.
If $c\ne c'$ and $r$ is uniform in $\bits^m$, then for fixed
$z,z'\in\bits^m$, $\tilde z\in\bits^{m+1}$ and $b\in\bits$,
\begin{align*}
 |\E_r W_c(r,z)W_{c'}(r,z')|&\le 2^{-\lfloor m/6\rfloor},\\
 |\E_r W_c(r,z)W_{c'}(rb,\tilde z)|&\le 2^{-\lfloor m/6\rfloor}.
\end{align*}
\end{lemma}
\begin{proof}
For $r\ne r'$, flipping a bit of $z$ where $r,r'$ differ reverses the
product. For $r=r'$ the product is one. For the last two bounds,
choose $i$ where $c_i\ne c'_i$. In every complete block of $r$
the factor involving $(u_i,v_i)$ has the form
$(-1)^{u_iv_i+\alpha u_i+\beta v_i}$. Its average has absolute
value $1/2$, by first averaging in $v_i$. The disjoint pairs are
independent, and all remaining factors have absolute value one.
Appending a bit can complete one more block involving only the suffix
and that bit, so the same estimate applies.
\end{proof}

\section{The one-step density}

Write $e_{t,h,r}$ for the unit vector at a vertex, with distinct
vertices orthogonal. Abbreviate $e_{0,h,r_0}$ to $e_j$.
For $x$ as above, put $\bar h=1-h$ and
$w_{t,r}(x)=\epsilon_t W_c(r,z_t)$.
At levels $t\equiv a\pmod2$ define
\begin{align*}
 U_t(x)&=\frac2{\sqrt{N_t}}\sum_{r\in\bits^{72+t}}
 w_{t,r}(x)\big(e_{t,\bar h,r}+\tau e_{t+1,\bar h,rb}\big),\\
 V_t(x)&=\frac2{\sqrt{N_t}}\sum_{r\in\bits^{72+t}}
 w_{t,r}(x)\big(e_{t,\bar h,r}-\tau e_{t+1,\bar h,rb}\big).
\end{align*}
At all other levels set $U_t(x)=V_t(x)=0$. For $T\ge0$ put
\begin{gather*}
 F_T(x)=\sigma e_j+\sum_{t=0}^T U_t(x),\qquad
 G_T(x)=-\sigma e_j+\sum_{t=0}^T V_t(x),\\
 K_T(x,y)=1+\ip{F_T(x)}{G_T(y)}.
\end{gather*}
The parity restriction keeps active edges at different levels of
one state disjoint. Each active $U_t$ has squared norm
$(4/N_t)(N_t/2)\cdot 2=4$, and so does $V_t$. Thus neither vector
sum converges in norm as $T$ grows. We take limits only of the
scalar kernels $K_T$.

\begin{lemma}\label{positive}
The continuous functions $K_T$ take values in $[0,2]$, vanish on
pairs of the same color and converge uniformly on $S\times S$.
\end{lemma}
\begin{proof}
Use primes for the data of $y$. If $h\ne h'$, the two root terms
are orthogonal, as are all edge terms between the two states. Only
a root paired with a level-zero edge can contribute. Each of the
two possible contributions is bounded in absolute value by
$2/\sqrt M$, independently of $T$, so $|K_T-1|\le4/\sqrt M<1$.

Suppose $h=h'$. Both root--edge products vanish. For $c=c'$ all
edge--edge products vanish as well. Indeed, different active levels
are disjoint, and on the same level both states use the same edges
and the same $\tau$, with opposite signs in $U$ and $V$ at the child.
Thus $K_T=1-\sigma\sigma'\ind_{\{j=j'\}}$. This includes the
same-color case.

It remains to consider $h=h'$ and $c\ne c'$. Now $j\ne j'$.
Write $\eta_t=2^{-\lfloor(72+t)/6\rfloor}$. Whenever both terms are
active, the same-level inner product is
\[
 \ip{U_t(x)}{V_t(y)}
 =\frac4{N_t}(1-\tau\tau'\ind_{\{b=b'\}})
 \sum_{r\in\bits^{72+t}} w_{t,r}(x)w_{t,r}(y).
\]
Its absolute value is at most $4\eta_t$ by Lemma~\ref{signs}, since
there are $N_t/2$ summands. The adjacent-level inner product is
\[
 \ip{U_t(x)}{V_{t+1}(y)}
 =\frac{4\tau}{\sqrt{N_t N_{t+1}}}
 \sum_{r\in\bits^{72+t}}w_{t,r}(x)w_{t+1,rb}(y)
\]
when active. This has absolute value at most $2\eta_t$, as does
$\ip{U_{t+1}(x)}{V_t(y)}$ by the same argument with the roles
reversed. These bounds include inactive terms, which are zero.
All other pairs of levels are disjoint. Thus the sum of absolute
values of the level products is bounded by
\[
 8\sum_{t\ge0}\eta_t
   =8\cdot 6\cdot 2^{-12}\sum_{\ell\ge0}2^{-\ell}
   =\frac{3}{128}<1.
\]
Truncating both sums at $T$ omits at most $4\eta_T$ from the
two pairings between levels $T$ and $T+1$, and at most
$8\sum_{t>T}\eta_t$ from higher levels. This gives uniform convergence.
In the first two cases the kernels are already
independent of $T$. Each $K_T$ depends on finitely many discrete
coordinates, hence is continuous.
\end{proof}

\section{The two-step density}

Let $\Pi_t$ denote orthogonal projection onto the coordinates of
level $t$. All matrices in the next computation act on the space of
vertices through level $T+1$.
\begin{lemma}\label{cov}
Under $\mu$, both $F_T$ and $G_T$ have mean zero, and
\[
 \E [G_T F_T^{\mathsf T}]=-\frac{\Pi_{T+1}}{N_{T+1}}.
\]
\end{lemma}
\begin{proof}
Given $j$, the root sign and the random data at distinct levels
are independent. The root sign and each $w_{t,r}$ have conditional
mean zero. This gives the centering and removes all cross terms
between the root and edges or between different levels.
The root contribution is $-\Pi_0/M$.

At fixed $t$, distinct $r$ give zero cross terms by
Lemma~\ref{signs}. Fix an edge from a parent with unit vector $e$
to a child with unit vector $f$. For a prescribed sign $\tau$, using
this edge with this sign requires four specified bits of $j$, namely
the opposite half, the parity of $t$, the last bit of the child and
the bit determining $\tau$. Its probability is $1/16$. Since
$w_{t,r}^2=1$, the edge contributes
\[
 \frac{4}{16 N_t}\sum_{\tau=\pm1}
 (e-\tau f)(e+\tau f)^{\mathsf T}
 =\frac{1}{2N_t}(ee^{\mathsf T}-ff^{\mathsf T}).
\]
Every parent occurs twice and each child once. Summing over edges
at level $t$ yields $\Pi_t/N_t-\Pi_{t+1}/N_{t+1}$. These differences
telescope against the root contribution.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm}]
Let $K$ be the uniform limit from Lemma~\ref{positive}. It is
continuous. Centering in Lemma~\ref{cov} gives both row and column
integrals of $K_T$ equal to one. The same holds for $K$, so
$P(x,dy)=K(x,y)\mu(dy)$ is a Borel transition kernel preserving
$\mu$. By the same two lemmas,
\begin{align*}
 \int K_T(x,z)K_T(z,y)\,\mu(dz)
 &=1+F_T(x)^{\mathsf T}\E[G_T F_T^{\mathsf T}]G_T(y)\\
 &=1-\frac{\ip{\Pi_{T+1}F_T(x)}{\Pi_{T+1}G_T(y)}}{N_{T+1}} .
\end{align*}
Only the child terms from level $T$ reach level $T+1$.
Each of the $N_{T+1}$ coordinate products in the numerator has
absolute value at most $(2/\sqrt{N_T})^2$. Thus the fraction is
bounded in absolute value by $4/N_T$. Uniform convergence and boundedness give
$\int K(x,z)K(z,y)\,\mu(dz)=1$ for every $x,y$. Integration over
$y$ in any Borel set proves $P^2(x,\cdot)=\mu$. The same-color
identity in Lemma~\ref{positive} implies the jump bound.

For completeness, prescribe on each integer interval $[m,n]$ the law
\[
 \mu(dx_m)P(x_m,dx_{m+1})\cdots P(x_{n-1},dx_n).
\]
Integrating out either endpoint gives the shorter interval law by
invariance and normalization. Taking marginals therefore gives
consistent laws on all finite subsets of $\mathbb Z$. The Kolmogorov
extension theorem applies since $S$ is compact metrizable. The
resulting law on the product Borel space $S^{\mathbb Z}$ is
shift-invariant. The integral identity for the conditional law of
$X_{i+1}$ given the past, with kernel $P(X_i,\cdot)$, holds on
finite past cylinders by construction and extends to the entire
past by the monotone class theorem. Finally, for Borel $A,B$,
\[
 \mathbb P(X_0\in A,X_2\in B)
   =\int_A P^2(x,B)\,\mu(dx)=\mu(A)\mu(B).
\]
The jump bound holds simultaneously at all integer times by a
countable intersection.
\end{proof}

\section*{Scope of the formalization}
The accompanying Lean~4 project checks the sign estimate, the
bounds on the density from the three cases in Lemma~\ref{positive},
the algebra of the covariance cancellation and two-step integral,
and the passage to the limit under their stated hypotheses.
The identification of the explicit forest construction with those
hypotheses and the construction of the stationary process are proved
in the text. The project README lists the precise interfaces.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed all proofs, wrote the manuscript
and the Lean code, and conducted the internal reviews.
There has been no independent human verification.


\begin{thebibliography}{3}
\raggedright
\bibitem{HHL}
A.~E. Holroyd, T.~Hutchcroft and A.~Levy,
\emph{Mallows permutations and finite dependence},
Ann. Probab. \textbf{48} (2020), 343--379.
\href{https://doi.org/10.1214/19-AOP1363}{doi:10.1214/19-AOP1363}.
\href{https://api.repository.cam.ac.uk/server/api/core/bitstreams/0f082b12-324c-44d3-af78-e125a1e957ee/content\#page=48}{Accepted manuscript, p.~48},
also \href{https://arxiv.org/abs/1706.09526}{arXiv:1706.09526},
Sections~9 and 11(iv).
\bibitem{HL}
A.~E. Holroyd and T.~M. Liggett,
\emph{Finitely dependent coloring},
Forum Math. Pi \textbf{4} (2016), e9.
\href{https://doi.org/10.1017/fmp.2016.7}{doi:10.1017/fmp.2016.7}.
\href{https://arxiv.org/pdf/1403.2448\#page=19}{arXiv:1403.2448, p.~19}.
\bibitem{Longla}
M.~Longla,
\emph{Copulas, $m$-dependence, and Markov chains},
TEST \textbf{35} (2026), 406--439.
\href{https://doi.org/10.1007/s11749-026-01003-0}{doi:10.1007/s11749-026-01003-0}.
\end{thebibliography}
\end{document}